\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=10mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,xcolor,titlesec,fancyhdr}
\definecolor{ink}{HTML}{19324B}
\definecolor{sea}{HTML}{116763}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={Equal sums of fourth powers of divisors},pdfauthor={Yuuki Miwa},
  pdfsubject={Noninjectivity of the fourth-power sum-of-divisors function}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{0.75em}{}
\titlespacing*{\section}{0pt}{13pt plus 1pt}{6pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\Z}{\mathbb Z}

\newcommand{\bits}{\{0,1\}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\T}{\mathsf T}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\paper}{Equal sums of fourth powers of divisors}
\begin{document}
\thispagestyle{first}
\begin{center}
  {\fontsize{21}{25}\selectfont\bfseries\color{ink}\paper\par}
  \vspace{6pt}
  {\large Contributed by Yuuki Miwa\par}
\end{center}
\vspace{3pt}
\begin{list}{}{\leftmargin=1.6em\rightmargin=1.6em}
\item\small\textbf{\color{sea}Abstract.}\enspace
The function $\sigma_4(n)=\sum_{d\mid n}d^4$ takes a single value on more than $2^{49959}$ distinct odd squarefree integers whose prime factors are at most $4.2\times 10^{12}$. We encode the choice of primes by binary variables and use Vaaler's cube section theorem to bound the size of a fiber of an integer matrix. The accompanying data and verifier certify the required determinant bound by integer arithmetic. A sumset inequality then gives more than $2^{79182}$ coprime pairs with equal fourth-power divisor sums. The argument proves existence without exhibiting a pair.
\end{list}

\section{The question and the result}
For a nonnegative integer $k$, write $\sigma_k(n)=\sum_{d\mid n}d^k$. In OEIS entry
A158915, Noe \cite{noe} asks whether
\[
 a(k)=\min\{u\ge 1:\ \sigma_k(u)=\sigma_k(v)\text{ for some integer }v>u\}
\]
exists for every $k$. Ximenez \cite{ximenez} asks whether any $\sigma_k$ is injective.
Noe gives $\sigma_3(184926)=\sigma_3(194315)$ and reports
$a(4)>10^8$. We prove that $a(4)$ exists and give an upper bound. Its exact value is
left open. Write $\omega(u)$ for the number of distinct prime factors of $u$.

\begin{theorem}\label{main}
Let $X=4.2\times10^{12}$ and let $\mathcal S$ be the odd squarefree positive integers
with all prime factors at most $X$. There is a set $\mathcal F\subseteq\mathcal S$ of
size greater than $2^{49959}$ on which $\sigma_4$ is constant. Moreover, there are
more than $2^{79182}$ pairs $u<v$ in $\mathcal S$ satisfying
\[
 \gcd(u,v)=1,\qquad \sigma_4(u)=\sigma_4(v),\qquad \omega(u)=\omega(v).
\]
At least one such pair satisfies $\omega(u)=\omega(v)\le 829858$.
\end{theorem}

\section{Encoding the prime choices}
For each of a finite list of distinct odd primes $p\le X$, the certificate specifies an
integer $c_p$ and a factorization $p^4+1=2\prod_h q_{p,h}$ with $q_{p,h}>1$.
The set of nonzero absolute values $\abs{c_p}$ is $\{1,\ldots,n\}$. Given $x\in\bits^n$, put
\[
 e_p(x)=\begin{cases}
 x_j & c_p=j>0,\\
 1-x_j & c_p=-j<0,\\
 0 & c_p=0,
 \end{cases}
 \qquad f(x)=\prod_p p^{e_p(x)},\qquad
 \sigma_4(f(x))=\prod_p (p^4+1)^{e_p(x)} .
\]
The last identity follows by multiplicativity. Each bit controls at least one prime,
so unique factorization makes $f$ injective.

Let $A_{qp}$ count occurrences of the integer $q$ in the list $2,q_{p,1},q_{p,2},\ldots$,
including repetitions. The multiplicity of this label in the output is
\[
 \sum_p A_{qp}e_p(x)=\sum_{c_p<0} A_{qp}+\sum_{j=1}^n B_{qj}x_j,\qquad
 B_{qj}=\sum_{c_p=j} A_{qp}-\sum_{c_p=-j} A_{qp}.
\]
Discard zero rows of $B$, since their multiplicities are constant. Thus $Bx=Bx'$ implies
$\sigma_4(f(x))=\sigma_4(f(x'))$. This implication needs only the product identities
for the labels, even if some labels are composite.

\newpage
\section{A large fiber in the binary cube}
Let $B$ be any integer matrix with $m$ rows and $n>m$ columns. Fix an order of its
rows $b_1,\ldots,b_m$. Retain a row exactly when it lies outside the real span of its
predecessors. Let $C$ be the matrix of retained rows, $r$ their number, and $k=n-m$.

\begin{lemma}\label{fiber}
If $\det(CC^{\T})\le U$, some fiber of $x\mapsto Bx$ on $\bits^n$ has at least
$2^k/\sqrt U$ elements.
\end{lemma}

\begin{proof}
Set $V=\ker B=\ker C$, $s=\dim V=n-r\ge k$, and $\Lambda=V\cap\Z^n$.
Since $C$ is integral, $\Lambda$ is a full lattice in $V$. Lift a basis of
$C\Z^n$ to vectors of $\Z^n$ and adjoin a basis of $\Lambda$. These vectors form a
basis of $\Z^n$ by the kernel and image description. Its volume, one, is the product
of $\covol(\Lambda)$ and the $r$-volume of the lifts projected orthogonally onto
$V^\perp$. On $V^\perp$, the map $C$ scales volume by $\sqrt{\det(CC^{\T})}$.
The images of the projected lifts span a parallelepiped of volume
$[\Z^r:C\Z^n]$. Consequently
\[
 \covol(\Lambda)=\frac{\sqrt{\det(CC^{\T})}}{[\Z^r:C\Z^n]}\le\sqrt U .
\]

Vaaler's cube section theorem \cite[p.~544, corollary to Theorem~1]{vaaler}
gives $\vol_s(W)\ge 2^s$ for $W=V\cap(-1,1)^n$, by scaling the unit cube.
The boundary has measure zero in $V$. If $P$ is a fundamental parallelepiped
of $\Lambda$, its lattice translates tile $V$ up to null sets. Hence
\[
 \frac{1}{\vol_s(P)}\int_P\sum_{\lambda\in\Lambda}
 {\bf 1}_W(t+\lambda)\,dt
 =\frac{\vol_s(W)}{\covol(\Lambda)}
 \ge\frac{2^k}{\sqrt U}.
\]
Choose $t$ for which $(t+\Lambda)\cap W$ contains at least this many points.
In each coordinate subtract the minimum of that coordinate over the chosen points.
All coordinate differences are integers of absolute value strictly less than two,
so the translated points belong to $\bits^n$. Their pairwise differences still lie in
$\Lambda$, giving the desired common image under $B$.
\end{proof}

\section{Bounding the determinant without computing the rank}
Choose any $r_i$ of the form $b_i-\sum_{j<i}\alpha_{ij}b_j$. At every retained
row the Gram--Schmidt length is at most $\norm{r_i}_2$, since the retained predecessors
span all preceding rows. The Gram determinant is the product of the squared
Gram--Schmidt lengths. Including a factor of at least one for every omitted row gives
\begin{equation}\label{bound}
 d_i=\max\{4096,\lceil4096\norm{r_i}_2^2\rceil\},\qquad
 D=\prod_{i=1}^m d_i,\qquad \det(CC^\T)\le U=\frac{D}{2^{12m}} .
\end{equation}
Thus we can compute an upper bound using every row, without deciding which rows
were retained. For example, if $b_j=(1,0,1)$ precedes $b_i=(1,1,0)$, subtracting
$b_j/2$ reduces the squared length of $b_i$ from $2$ to $3/2$.

\topic{Choosing the residuals}
Sort the nonzero rows by increasing squared norm, breaking ties by decreasing
label $q$. Initialize $R=2^{16} b_i$. Scan the nonzero columns of $b_i$ in increasing
order. For each column list all earlier rows nonzero there with at most 32 nonzero
entries, in row order. Keep only the first occurrence of each row. Visit this list
once forwards and once backwards, updating
\[
 t=\operatorname{round}\!\left(\frac{\langle R,b_j\rangle}{\norm{b_j}_2^2}\right),
 \qquad R\gets R-tb_j
\]
at each visit. Round ties away from zero. Skip both passes for the row labeled $2$
and for rows with at least 2048 nonzero entries. In every case take $r_i=2^{-16}R$.

\newpage
\section{The finite computation}\label{check}
The source archive contains \texttt{anc/verify.py} and 38 CSV files. The verifier
reconstructs the primes, their signed group numbers and the factor lists, then
builds $B$ and computes \eqref{bound}. It gives the following results.

\begin{center}
\renewcommand{\arraystretch}{1.09}
\begin{tabular*}{0.92\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
\textbf{\color{ink}Quantity} & \textbf{\color{ink}Verified value}\\
\midrule
Distinct odd primes in the table & $3\,340\,171$\\
Largest input prime & $4\,199\,994\,907\,363$\\
Active primes $N=\#\{p:c_p\ne 0\}$ & $3\,319\,433$\\
Binary variables $n$ & $2\,408\,901$\\
Nonzero rows $m$ & $1\,026\,077$\\
Dimension lower bound $k=n-m$ & $1\,382\,824$\\
Nonzero entries of $B$ & $27\,928\,303$\\
Largest squared row norm & $1\,836\,191$\\
$\lfloor\log_2 D\rfloor$ & $14\,978\,652$\\
$\lfloor\log_2 U\rfloor$ & $2\,665\,728$\\
\bottomrule
\end{tabular*}
\end{center}

\noindent
Put $b=49959$. The bit length of the integer $D$ gives
\[
 D<2^{14\,978\,653}<2^{14\,978\,654}=2^{12m+2k-2b}.
\]
The verifier also compares these integers directly. Thus $2^k/\sqrt{U}>2^b$.
By Lemma~\ref{fiber} a fiber contains more than $2^b$ bit vectors. Applying $f$ to
this fiber gives the set $\mathcal F$ of Theorem~\ref{main}.

\topic{Input primes}
The verifier checks that the $p$ are odd, strictly increasing and in $[3,X]$.
It sieves up to $\lfloor\sqrt{\max p}\rfloor$ and tests every odd prime
$\ell\le\sqrt p$ for each $p$. To speed up trial division it checks an inverse
$w$ of $\ell$ modulo $H=2^{64}$ and uses
\[
 \ell\mid p \quad\Longleftrightarrow\quad
 (pw\bmod H)\le\lfloor(H-1)/\ell\rfloor.
\]
Indeed, if $\ell\mid p$ the residue is $p/\ell$. In the other direction, the residue
times $\ell$ is congruent to $p$ and lies in $[0,H)$, so equals $p$.

\topic{Reconstructing the rows}
Any odd prime divisor $q$ of $p^4+1$ gives $p$ order eight modulo $q$, hence
$q\equiv1\pmod 8$. This allows the verifier to restore the small factors up to
$65535$ by trial division. From the remaining factors the CSV records omit one
largest factor, recovered by exact division. The verifier checks every product
$2\prod_h q_{p,h}=p^4+1$ and the occurrence of every group index $1,\ldots,n$.
It sums signed multiplicities, including the label $2$, before deleting zero rows.

\topic{Exact arithmetic}
Each rounded step minimizes $\norm{R-tb_j}_2^2$ over integer $t$, so the squared
length never increases. It is bounded by $2^{32}\cdot 1\,836\,191<2^{53}$.
Cauchy--Schwarz bounds even partial dot products by $2^{16}\cdot 1\,836\,191<2^{37}$.
The checker recomputes each final squared length, using
$d_i=\max\{4096,\lceil\norm{R}_2^2/2^{20}\rceil\}$. It uses arbitrary-precision
integers for the factorizations and the product $D$. No floating-point logarithms
enter the comparison.

\topic{How the groups arise}
Suppose $z_p$ is the difference between two choices of whether to include $p$.
In the equations $\sum_p A_{qp}z_p=0$, a row with a single term forces its
variable to vanish. A row with two coefficients of equal absolute value identifies
two variables up to sign. Repeating these steps suggests which primes to exclude,
select together, or select oppositely. The proof checks the resulting choices directly.

\newpage
\section{Coprime pairs}
Let $M=\abs{\mathcal F}>2^b$ with $b=49959$. For distinct $a_1,a_2\in\mathcal F$
divide out $d=\gcd(a_1,a_2)$, obtaining $u=a_1/d$ and $v=a_2/d$. Squarefreeness
ensures $\gcd(d,u)=\gcd(d,v)=1$, so cancelling $\sigma_4(d)$ gives
$\sigma_4(u)=\sigma_4(v)$. For odd primes $p$ we have $p^4+1\equiv2\pmod{16}$.
Hence $v_2(\sigma_4(u))=\omega(u)$, and likewise for $v$, giving $\omega(u)=\omega(v)$.

\topic{Counting distinct pairs}
Represent $\mathcal F$ by the set $A\subseteq\bits^N$ of its prime incidence vectors.
The binary cube sumset inequality of Woodall and of Hajela and Seymour
\cite{woodall,hs} gives $\abs{E+F}\ge(\abs E\abs F)^{\log_4 3}$ for
$E,F\subseteq\bits^N$, with addition in $\Z^N$.
See also \cite[Theorem~1.4, (1.13)]{becker}. Taking $E=A$ and $F=\mathbf 1-A$ yields
\[
 \abs{A-A}=\abs{A+(\mathbf 1-A)}
 \ge M^{\log_2 3}>3^b.
\]
Each nonzero difference specifies exactly the two disjoint prime supports remaining
after cancellation, by its positive and negative coordinates. Unique factorization
recovers the difference from the ordered pair. Opposite differences exchange the
two integers. Thus the number of pairs with $u<v$ is at least
$(\abs{A-A}-1)/2>(3^b-1)/2>2^{79182}$. The common output can vary between pairs.

\topic{Bounding the size of one pair}
Choose two distinct members of $\mathcal F$ uniformly. A prime present in $w$
members has probability $2w(M-w)/(M(M-1))\le M/(2(M-1))$ of occurring in exactly
one of them. Summing over primes bounds the expected number of differing coordinates,
which is the expectation of $2\omega(u)$. Since $M-1>N$, some pair satisfies
\[
 \omega(u)=\omega(v)\le\frac{NM}{4(M-1)}<\frac{N+1}{4}.
\]
This gives $\omega(u)\le829858$ and completes the proof of Theorem~\ref{main}.
In particular $a(4)\le X^{829858}$.

\topic{Avoiding prescribed primes}
For any $t\le b$ specified primes, record their incidences and the residue of each
member of $\mathcal F$ modulo $2^{b-t+1}$. Oddness leaves at most $2^t2^{b-t}=2^b$
records. Two members have the same record. Cancelling their odd common divisor
removes every specified prime and preserves $u\equiv v\pmod{2^{b-t+1}}$.

\medskip
\begingroup\small
\topic{Computational provenance}
ChatGPT produced the initial argument, search code, numerical tables and C++ checker. OpenAI Codex prepared the English manuscript, incorporated the sumset argument from earlier working notes, converted the tables to CSV, and wrote and ran a Python verifier using the same numerical certificate.
The search need not be exhaustive. Its heuristics are described in \texttt{anc/README.txt}.

\endgroup

\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{becker} L.~Becker, P.~Ivanisvili, D.~Krachun and J.~Madrid,
\href{https://doi.org/10.1007/s00493-025-00180-0}{Discrete Brunn--Minkowski inequality for subsets of the cube},
\emph{Combinatorica} \textbf{45} (2025), Art.~48. \href{https://arxiv.org/abs/2404.04486}{arXiv:2404.04486}.
\bibitem{hs} D.~Hajela and P.~Seymour,
\href{https://doi.org/10.1007/BF02579363}{Counting points in hypercubes and convolution measure algebras},
\emph{Combinatorica} \textbf{5} (1985), 205--214.
\bibitem{noe} T.~D.~Noe, \href{https://oeis.org/A158915}{Sequence A158915},
\emph{The On-Line Encyclopedia of Integer Sequences}, 2009.
\bibitem{vaaler} J.~D.~Vaaler,
\href{https://msp.org/pjm/1979/83-2/pjm-v83-n2-p24-p.pdf}{A geometric inequality with applications to linear forms},
\emph{Pacific J. Math.} \textbf{83} (1979), 543--553.
\bibitem{woodall} D.~R.~Woodall,
\href{https://doi.org/10.1112/S0025579300008913}{A theorem on cubes},
\emph{Mathematika} \textbf{24} (1977), 60--62.
\bibitem{ximenez} Ximenez, \href{https://math.stackexchange.com/q/3781258}{Are there $k$ for which $\sigma_k$ is an injection?}
\emph{Mathematics Stack Exchange}, 2020.
\end{thebibliography}
\end{document}